\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[hmargin=0.98in,top=0.9in,bottom=0.91in,headheight=14pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs,tabularx,array,enumitem}
\usepackage{tikz,xcolor,graphicx,caption,fancyhdr,needspace,placeins}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{163746}
\definecolor{accent}{HTML}{166E6E}
\definecolor{rust}{HTML}{A54E36}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,bookmarksnumbered=true,pdfborder={0 0 0}]{hyperref}
\hypersetup{pdftitle={Local independent sets and the independence numbers of odd-length de Bruijn graphs},pdfsubject={Proposed proofs in measurable combinatorics},pdfauthor={Proofs and People project draft}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}

\numberwithin{equation}{section}
\setlist{topsep=4pt,itemsep=2pt,parsep=0pt}
\begin{document}
\thispagestyle{plain}
{\color{accent}\sffamily\small\bfseries PROOFS \& PEOPLE\enspace /\enspace PROPOSED PROOF}\par
\vspace{.6em}
{\color{ink}\raggedright\fontsize{24}{27}\selectfont\bfseries Local independent sets and the independence numbers of odd-length de Bruijn graphs\par}
\vspace{.4em}
{\small 23 November 2026}\par
\vspace{.55em}\hrule\vspace{.65em}
\par\medskip{\small\noindent\textbf{Offered by Jonathan A. Noel, University of Victoria.} I am giving this draft away under \href{https://creativecommons.org/publicdomain/zero/1.0/}{\underline{CC0}}. If you check, develop and write up the proof, you are welcome to publish the resulting paper under your own names. A personal acknowledgement to me is optional. Please visit \href{https://proofsandpeople.org/\#P000042}{\underline{Proofs and People project P000042}} to join the team or volunteer to coordinate it.\par}\medskip

For a sliding-window independent-set rule with an odd number of iid inputs, we give the maximum selection probability for every label law. One Borel rule attains that maximum on each cyclic rotation orbit. A Fourier coefficient at frequency $(n-1)/2$ gives the rule on ordinary orbits, and a completion argument handles the zero coefficient. For $q$ letters and odd $n\ge3$, if $N_q(n)$ counts rotation orbits, the independence number is $(q^n-N_q(n))/2$ with loops retained and one greater with loops deleted. This attains Lichiardopol's upper bound \cite{Lich} and includes the lengths previously treated by Majer and Novaga \cite{MN26}.\par

\section{The sliding-window problem}\label{sec:debruijn}
\begingroup

\newcommand{\E}{\mathbb E}

\newcommand{\N}{\mathcal N}

\newcommand{\ind}{\mathbf 1}

Let $U_i$, $i\in\mathbb Z$, be independent labels with common law $\nu$ on a standard Borel space $K$. A measurable rule with window length $n=2r+1$ selects site $i$ according to the labels $U_{i-r},\ldots,U_{i+r}$. We require that adjacent sites are almost surely never both selected, and maximise the probability that the rule selects the origin. For every non-point-mass law this is precisely the measurable independent-set problem on the Bernoulli shift graph with the stated locality constraint. For a point mass we use the same adjacent-site condition on the integer path. The orientation of $\mathbb Z$ is available to the rule.

For $w\in K^n$, let $d(w)$ be its least cyclic period, equivalently the number of distinct cyclic rotations of $w$. Write $W=(U_1,\ldots,U_n)$.
\begin{theorem}\label{debruijn:t:local}
For every odd $n\ge3$, the maximum selection probability is
\[
 \E\!\left[\frac{d(W)-1}{2d(W)}\right].
\]
There is one Borel rule for each $K$ and $n$ which attains this maximum simultaneously for every $\nu$. The rule gives an independent set for every input sequence.
\end{theorem}
For odd prime $n$ the formula becomes
\[
  \frac{n-1}{2n}\left(1-\sum_{a:\,\nu(\{a\})>0}\nu(\{a\})^n\right).
\]
In particular, for atomless labels the density is $(n-1)/(2n)$. This last value is already known from the sliding-window variational results of Majer and Novaga \cite{MN12,MN26}, building on Trotter and Winkler \cite{TW}. For discrete labels, words of smaller period have positive probability. The assertion here is an exact formula for that regime and a simultaneous optimiser on individual necklaces.

\section{One rule for all necklaces}
Identify $K$ with a Borel subset of $[0,1]$ by a Borel isomorphism. For a word $w=(w_0,\ldots,w_{n-1})$, put
\[
 P(w)=(w_0,\ldots,w_{n-2}),\qquad Q(w)=(w_1,\ldots,w_{n-1}).
\]
Any Borel map $b:K^{n-1}\to\{0,1\}$ gives an independent rule
\[
 I_b(w)=b(P(w))\big(1-b(Q(w))\big)
\]
because consecutive words share a window of length $n-1$. Under cyclic rotation $I_b$ counts the transitions from one to zero in a cyclic binary sequence. A binary sequence on a cycle of odd length $d$ has at most $(d-1)/2$ such transitions.

\begin{lemma}\label{debruijn:l:necklace}
There is a Borel map $b$ for which every rotation orbit of size $d$ contains exactly $(d-1)/2$ words $w$ with $I_b(w)=1$.
\end{lemma}
\begin{proof}
Set $r=(n-1)/2$ and $z=\exp(2\pi i r/n)$, a primitive $n$th root of unity. For a window $y=(y_1,\ldots,y_{n-1})$, put
\[
   H(y)=\sum_{j=1}^{n-1} z^j y_j.
\]
For a cyclic word $w$, with indices taken modulo $n$, let
\[
   C_t=\sum_{j=0}^{n-1}z^j w_{t+j},\qquad
   y_t=(w_{t+1},\ldots,w_{t+n-1}).
\]
Then $C_t=w_t+H(y_t)$ and $C_{t+1}=z^{-1}C_t$. In particular, the sign of $\operatorname{Im} C_t$ is visible from $y_t$ alone. Set $b(y)=1$ when $\operatorname{Im} H(y)<0$ and $b(y)=0$ when $\operatorname{Im} H(y)>0$.

First suppose that $C_0\ne0$. The $C_t$ are distinct, so the orbit has size $n$. For a generic initial phase, the open lower semicircle contains either $r$ or $r+1$ consecutive vertices of the regular $n$-gon in angular order. Its complement contains the others. Advancing $t$ by one moves $r$ places around the polygon, up to sign. The smaller colour class consists of $r$ consecutive vertices in angular order, so no two of its vertices are consecutive in time. There are exactly $2r$ changes of colour and $r$ descents. At a nongeneric phase at most one $C_t$ lies on the real axis, because $n$ is odd. Either assignment there agrees with a small rotation of the initial phase and therefore gives the same number of descents.

Now suppose that $C_0=0$. Every $y_t$ is a tie. A given window $y$ has at most one completion with vanishing coefficient, since its missing letter must equal $-H(y)$. Thus the windows of distinct exceptional necklaces are disjoint, and the windows within any one necklace distinguish its distinct rotations. On each such necklace list the rotations in time order starting with the lexicographically least word. On their (missing-first-letter) windows put the successive values $0,1,0,1,\ldots,0$. An odd orbit of length $d$ then has exactly $(d-1)/2$ descents. Put $b=0$ on any remaining ties. These assignments agree with the count already proved on nonexceptional orbits, where each tie may be set arbitrarily. The rule is Borel because completion, membership in $K$, minimum among finitely many rotations, and least period are Borel operations. Finally $P(\rho^t w)=y_{t-1}$ and $Q(\rho^t w)=y_t$ for the left rotation $\rho$, so the descents are exactly the selected words.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\fill[accent!12] (-1.55,0) arc[start angle=180,end angle=360,radius=1.55]--cycle;
\draw[black!45] (0,0) circle(1.55);\draw[black!45] (-1.8,0)--(1.8,0);
\foreach \t in {0,...,6}{\pgfmathsetmacro{\ang}{18-360*3*\t/7}\fill[ink] (\ang:1.55) circle(2.1pt);\node[font=\scriptsize] at (\ang:1.85) {$C_{\t}$};}
\draw[accent,thick,-{Stealth[length=1.8mm]}] (18:1.51)--({18-360*3/7}:1.51);
\node[anchor=west,text width=6.0cm,align=left] at (2.55,0) {One shift changes the phase by three sevenths of a turn. The three vertices in the smaller semicircle class are separated in time order, so the cyclic binary word has three descents.};
\end{tikzpicture}
\caption{A nonzero Fourier coefficient for a word of length seven. The imaginary part, hence the semicircle class, is determined even when one letter is hidden. A separate completion rule handles a vanishing coefficient.}
\label{fig:fourier}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{debruijn:t:local}]
For any $b$, averaging over rotations preserves the law of $W$. The upper bound on cyclic descents and Lemma~\ref{debruijn:l:necklace} therefore give the claimed optimum among rules $I_b$. To cover all almost surely independent rules, represent a rule by a Borel set $A\subseteq K^n$ up to $\nu^n$-null sets. For a shared window $y\in K^{n-1}$ put
\[
  L(y)=\int \ind_A(a,y)\,d\nu(a),\qquad R(y)=\int \ind_A(y,a)\,d\nu(a).
\]
Conditional independence of the two outer labels gives $\int L(y)R(y)\,d\nu^{n-1}(y)=0$. With $b(y)=\ind_{\{R(y)>0\}}$ it follows that almost every $w\in A$ has $b(P(w))=1$ and $b(Q(w))=0$. Consequently $\nu^n(A)\le \E I_b(W)$, as required.
\end{proof}

\section{The independence number of odd-length de Bruijn graphs}
Let $B(n,q)$ have vertex set $\{0,1,\ldots,q-1\}^n$ and arcs $u\to v$ when $Q(u)=P(v)$. Write $\alpha_{\mathrm{loop}}$ for the independence number with loops retained, and $\alpha$ for the independence number of the simple graph obtained by deleting self-loops and forgetting orientations. Let
\[
 N_q(n)=\frac1n\sum_{s\mid n}\varphi(s)q^{n/s}
\]
be the number of rotation orbits, by Burnside's lemma.
\begin{corollary}\label{debruijn:c:db}
For every odd $n\ge3$ and $q\ge2$,
\[
   \alpha_{\mathrm{loop}}(B(n,q))=\frac{q^n-N_q(n)}{2},
   \qquad
   \alpha(B(n,q))=\frac{q^n-N_q(n)}{2}+1.
\]
\end{corollary}
\begin{proof}
Every rotation orbit of size $d$ permits at most $(d-1)/2$ selected vertices when loops are retained. Summing over orbits gives $(q^n-N_q(n))/2$, and Lemma~\ref{debruijn:l:necklace} attains the bound.

For the graph with loops deleted, Lichiardopol's odd-length upper bound \cite[Proposition 4.3(b)]{Lich} is $(q^n-N_q(n))/2+1$. To meet it, apply the construction with the usual ordering of the letters. Our choice on the exceptional constant necklace gives $b(0,\ldots,0)=0$. For $a>0$ the window $(a,0,\ldots,0)$ has $\operatorname{Im} H=a\sin(2\pi r/n)>0$, hence also receives value zero. Thus every neighbour of the constant word $0^n$ has a prefix coloured zero, whether its exceptional letter appears first or last. We may adjoin $0^n$.
\end{proof}
For example, $N_2(15)=(2^{15}+2\cdot2^5+4\cdot2^3+8\cdot2)/15=2192$, giving $15288$ with loops retained and $15289$ with loops deleted. For $n=17$ the two answers are $61680$ and $61681$.

Lichiardopol obtained the upper bound used here in 2006. Cartwright, Cueto and Tobis \cite{CCT} discuss his conjecture for odd prime lengths. Majer and Novaga \cite{MN26} gave computer-assisted optimal constructions for lengths 11, 13 and 17 in their revised preprint and surveyed the earlier exact results for lengths 3, 5 and 7. The binary odd-length equality was also conjectured by von Br\"omssen in OEIS entry A006946 \cite{OEIS}. A related roots-of-unity embedding at frequency one occurs in Mykkeltveit's proof of Golomb's conjecture on decycling de Bruijn graphs \cite{Mykk}. The frequency $(n-1)/2$ used here makes consecutive rotations nearly antipodal, so that a semicircle cut gives the maximum possible number of descents.

\endgroup

\par\FloatBarrier\Needspace{8\baselineskip}

\par\smallskip\noindent\textit{Provenance.} ChatGPT generated this proposed proof in response to questions posed by Jonathan Noel. The draft is offered for independent mathematical review.


\begin{thebibliography}{99}

\bibitem{Lich} N. Lichiardopol, Independence number of de Bruijn graphs, \emph{Discrete Math.} \textbf{306} (2006), 1145--1160. \href{https://doi.org/10.1016/j.disc.2005.10.032}{doi:10.1016/j.disc.2005.10.032}.



\bibitem{MN26} P. Majer and M. Novaga, On the independence number of de Bruijn graphs, revised preprint (2026). \href{https://arxiv.org/abs/2604.14671v2}{arXiv:2604.14671v2}.



\bibitem{MN12} P. Majer and M. Novaga, Monotone paths in random hypergraphs, \emph{Electron. J. Combin.} \textbf{19} (2012), no.~2, P17.



\bibitem{TW} W. T. Trotter and P. Winkler, Ramsey theory and sequences of random variables, \emph{Combin. Probab. Comput.} \textbf{7} (1998), 221--238.



\bibitem{CCT} D. A. Cartwright, M. A. Cueto and E. A. Tobis, The maximum independent sets of de Bruijn graphs of diameter 3, \emph{Electron. J. Combin.} \textbf{18} (2011), P194.



\bibitem{OEIS} OEIS Foundation, \emph{The On-Line Encyclopedia of Integer Sequences}, entry \href{https://oeis.org/A006946}{A006946}, comment of P. von Br\"omssen, February 29, 2020.



\bibitem{Mykk} J. Mykkeltveit, A proof of Golomb's conjecture for the de Bruijn graph, \emph{J. Combin. Theory Ser. B} \textbf{13} (1972), 40--45. \href{https://doi.org/10.1016/0095-8956(72)90006-8}{doi:10.1016/0095-8956(72)90006-8}.



\end{thebibliography}
\end{document}